\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Many similar copies of a planar pattern with bounded collinearity},pdfauthor={David LaPierre},
 pdfsubject={Discrete geometry},pdfkeywords={direct similarity, planar patterns, collinear points, general position}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape Similar patterns with bounded collinearity\hfil\normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{\vspace{-1.6em}Many similar copies of a planar pattern\\with bounded collinearity}
\author{David LaPierre\\[-1pt]
\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $P$ be a fixed planar pattern of at least three points, no $m$ of
which are collinear. For every $\varepsilon>0$ and all sufficiently
large $n$, we construct $n$ points with no $m$ collinear that contain
at least $n^{2-\varepsilon}$ distinct directly similar copies of $P$.
Any two selected copies have at most one point in common.
This proves Conjecture~1 of \'Abrego and Fern\'andez-Merchant.
If the real and imaginary parts of the normalized pattern generate a
field of transcendence degree $t$ over the rationals, the construction
gives at least $n^2\exp(-C_P(\log n)^{(t+1)/(t+2)})$ copies.
We lift pairs of endpoints to a collection of spherical slices.
A complex-linear projection preserves the similarities, and the slice
labels distinguish the copies even when the pattern has symmetries.
\end{abstract}

\section{Copies under a fixed collinearity restriction}

Can a set with no three points on a line contain nearly quadratically
many squares? More generally, let $P\subset\C$ be a fixed set of
$k\ge3$ points. A \emph{direct copy} of $P$ is a subset $a+bP$,
where $a,b\in\C$ and $b\ne0$. We count subsets once, regardless of the
number of maps realizing them. Write $S_P(X)$ for their number in $X$,
and $S_P(n,m)$ for the maximum over all $n$-point sets $X$ with no
$m$ points on a real line.

\'Abrego and Fern\'andez-Merchant~\cite[Theorem~7]{AF} proved that
the exponent approaches two when the allowed number of collinear
points tends to infinity. They asked whether the same holds with this
number fixed~\cite[Conjecture~1]{AF}. We give an affirmative answer.

\begin{theorem}\label{thm:fixed}
Fix $m\ge3$ and a pattern $P$ with no $m$ collinear points.
For every $\varepsilon>0$ there is $n_0(P,m,\varepsilon)$ such that
\[
                 S_P(n,m)\ge n^{2-\varepsilon}
                 \qquad(n\ge n_0).
\]
\end{theorem}

In both theorems the copies counted toward the lower bound may be
chosen so that any two share at most one point. The construction
achieves this directly.

Two distinct points and their images determine a direct similarity,
so the exponent cannot exceed two. For fixed $m$ the structural
results of \'Abrego, Elekes and Fern\'andez-Merchant~\cite[Corollary~1]{AEF}
give $S_P(n,m)=o(n^2)$. Thus the exponent and the proportion of pairs
supporting a copy have different limiting behavior.

Normalize $P$ by a direct similarity so that $0,1\in P$. This preserves
the copy family. Put
\[
 K=\Q(\Re h,\Im h:h\in P),\qquad
 t=\operatorname{trdeg}_{\Q}K .
\]
Changing the normalizing pair preserves $K$, since the change and
its inverse use complex field operations on the normalized points.

\begin{theorem}\label{thm:rate}
Under the hypotheses of Theorem~\ref{thm:fixed}, for some constant
$C_P>0$ and all sufficiently large $n$,
\begin{equation}\label{eq:rate}
 S_P(n,m)\ge n^2\exp\!\left(-C_P(\log n)^{(t+1)/(t+2)}\right).
\end{equation}
\end{theorem}

For algebraic normalized coordinates the loss is
$\exp(-O_P(\sqrt{\log n}))$. This includes the square. In the related
problem of counting collinear tuples, Solymosi and Stojakovi\'c~\cite{SS} obtained
the square-root logarithmic scale by constructing many $k$-point
lines with no $k+1$ collinear. A recent refinement~\cite{AP} gives
integer translates in this progression setting. Our aim is to allow
every prescribed shape, including noncollinear patterns with
transcendental coordinates. The same bound holds if the coordinates are algebraic over a field
generated by any $t$ algebraically independent reals. Using a
transcendence basis of the coordinate field minimizes $t$.

\section{A lift that retains the two endpoints}

For $p,q\in\C^d$ and $h\in P$ write
\[
 v_h(p,q)=(1-h)p+hq,\qquad
 y_h(p,q)=(v_h(p,q),h)\in\C^{d+1}.
\]
The last coordinate distinguishes the two endpoints even when $p=q$.
This device allows the counting argument to take place before projection.

\begin{lemma}\label{lem:lift}
Suppose $0,1\in P$, $m\ge3$ and no $m$ points of $P$ are collinear.
Let $\mathcal B$ be a finite nonempty collection of ordered pairs
$(p,q)$ in $\C^d\times\C^d$. Suppose that for each $h\in P$ the
squared norm of $v_h(p,q)$ is constant on $\mathcal B$.
Put $V_h=\{v_h(p,q):(p,q)\in\mathcal B\}$.
There exists a planar set with no $m$ collinear points of size
$\sum_{h\in P}|V_h|$ containing at least $|\mathcal B|$ distinct
direct copies of $P$, any two meeting in at most one point.
\end{lemma}

\begin{proof}
Let $Y=\bigcup_{h\in P}(V_h\times\{h\})$. At constant height a real
line meets $Y$ in at most two points, since the slice is contained in
a sphere. Equivalently, for $0<s<1$ one has
\[
 \norm{(1-s)x+sy}^2
 =(1-s)\norm{x}^2+s\norm{y}^2-s(1-s)\norm{x-y}^2 .
\]
On any other real line the last coordinate is injective and traces a
real line in $\C$. At most $m-1$ of its values lie in $P$.

Choose a complex-linear functional $\pi:\C^{d+1}\to\C$ that is
injective on $Y$ and preserves every real-noncollinear triple of $Y$.
Here is the existence argument. For differences $v,w$ from one vertex
of such a triple, the equation
\[
                \Im\bigl(\overline{\pi(v)}\,\pi(w)\bigr)=0
\]
is a proper real polynomial condition on the coefficients of $\pi$.
If $v,w$ are complex-linearly independent we may send them to $1,\ii$.
Otherwise $w=cv$ for a nonreal $c$, and any functional nonzero on $v$
works. A pair collision also imposes a proper condition, given by
$\abs{\pi(v)}^2=0$ for a nonzero difference $v$. The product of the
finitely many nonzero polynomials is nonzero and cannot vanish
everywhere over $\R$. For a functional avoiding the zero set, any
collinear $m$-tuple of images would have a collinear preimage,
by testing each triple through the first two points.

For every pair the map
\[
             h\longmapsto\pi(p,0)+h\,\pi(q-p,1)
\]
has nonzero slope by injectivity at heights zero and one.
If two selected copies share two distinct points, injectivity on the
entire union recovers the same two lifted points. Their heights are
distinct, since each copy has only one point at each height.
The affine maps $h\mapsto v_h(p,q)$ thus agree at two inputs.
They agree everywhere and evaluation at zero and one recovers
the same ordered pair $(p,q)$.
\end{proof}

\section{An elementary proof of the fixed-cap conjecture}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Write $P=\{h_1,\ldots,h_k\}$. Let $A_j$ be the set of values at
$(h_1,\ldots,h_k)$ of integer polynomials of total degree at most $j$
with coefficients of absolute value at most $3^j$. Then
\begin{equation}\label{eq:slow}
 (1-h_i)A_j+h_i A_j\subseteq A_{j+1},
 \qquad
 \log|A_j|\le \binom{j+k}{k}\log(2\cdot3^j+1).
\end{equation}
Indeed, from representatives $f,g$ form $f+X_i(g-f)$. Each
coefficient uses at most three old coefficients. Counting polynomials
gives the second assertion even if distinct polynomials have the same value.

Fix $\eta>0$ with $2/(1+\eta)>2-\varepsilon$. There is a $j$ for which
$a=|A_j|$ and $b=|A_{j+1}|$ satisfy $b\le a^{1+\eta}$.
Otherwise $\log|A_j|$ would grow at least geometrically from
$\log|A_0|=\log3$, contrary to~\eqref{eq:slow}. Fix such a $j$.

For each $(p,q)\in A_j^d\times A_j^d$ record the numbers $\nu_{uv}$
of coordinates $s$ having $(p_s,q_s)=(u,v)$ for each
$(u,v)\in A_j^2$. Some class $\mathcal B$ has size at least
$a^{2d}/(d+1)^{a^2}$. On this class
\[
       \norm{v_h(p,q)}^2=\sum_{u,v\in A_j}\nu_{uv}\abs{(1-h)u+hv}^2
\]
depends only on $h$. By~\eqref{eq:slow} each $V_h$ has at most $b^d$
elements. Lemma~\ref{lem:lift} therefore gives at least
$|\mathcal B|$ copies on at most $kb^d$ points.

Choose $d$ so that $kb^d\le n<kb^{d+1}$. Add points one at a time
off every line determined by two current points, avoiding the points
already used. This is possible because finitely many lines and points
cannot cover the plane. It preserves the cap and all existing copies.
Since $a,b$ were fixed before $n$ varied,
\[
 \log S_P(n,m)\ge 2d\log a-a^2\log(d+1)
 \ge \frac{2}{1+\eta}\log n-O_{P,\eta}(\log\log n).
\]
The choice of $\eta$ proves the assertion for all sufficiently large $n$.
\end{proof}

\section{Keeping only four real parameters}

The preceding proof records every coordinate type. Its loss is
unnecessarily large when the alphabet grows. We can replace the
entire record by four numbers. For $p,q\in\C^d$ put
$\langle p,q\rangle=\sum_j\overline{p_j}q_j$, and write
\[
 \Gamma(p,q)=(\norm{p}^2,\norm{q}^2,\Re\langle p,q\rangle,
                              \Im\langle p,q\rangle).
\]
The identity
\begin{equation}\label{eq:gram}
 \norm{v_h(p,q)}^2=
 \abs{1-h}^2\norm{p}^2+\abs h^2\norm{q}^2
 +2\Re\bigl(\overline{1-h}\,h\langle p,q\rangle\bigr)
\end{equation}
gives the hypothesis of Lemma~\ref{lem:lift} on any level set of
$\Gamma$. The fourth parameter matters for a general complex height.
For example, $(p,q)=(1,\ii)$ and $(1,-\ii)$ agree on the first
three entries, but at $h=\ii$ the squared norms are $1$ and $5$.

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Choose a transcendence basis $\tau=(\tau_1,\ldots,\tau_t)$ of $K$
over $\Q$. Since $K$ is finitely generated, it is a finite extension
of $\Q(\tau)$. Choose a basis $e_1,\ldots,e_s$ for this extension.
For positive integers $L,M$ let $A$ consist of the reals
\[
          \sum_{i=1}^s e_i f_i(\tau),
 \qquad f_i\in\Z[T_1,\ldots,T_t],\quad
 \deg_{T_j} f_i\le L,\quad
 \abs{\operatorname{coeff}(f_i)}\le M ,
\]
where the last bound is imposed on every coefficient. Write
$N_L=(L+1)^t$. For $t=0$ take $N_L=1$ and the $f_i$ to be integers.
Algebraic independence of $\tau$ and linear independence of the
$e_i$ make this representation unique. Hence
\[
                 X=(A+\ii A)^d,\qquad |X|=(2M+1)^{2sdN_L}.
\]
Take a largest class $\mathcal B$ in $X^2$ with common $\Gamma$.

\medskip
\noindent\textit{Counting the possible values.}
There are constants $b\in\Z_{\ge0}$ and $C\ge2$, independent of
$d,L,M$, for which
\begin{align}
 \label{eq:gramcount}
 |\mathcal B|&\ge
  (2M+1)^{4sdN_L}(C d N_L M^2)^{-4sN_{2L+b}},\\
 \label{eq:hostcount}
 \sum_{h\in P}|V_h|&\le k(CM)^{2sdN_{L+b}}.
\end{align}
Indeed, write the basis expansions of all products $e_i e_j$ and the
matrices of multiplication by $1,\Re h,\Im h$ for every $h\in P$.
A single nonzero polynomial $\Delta\in\Z[T_1,\ldots,T_t]$ clears all
denominators in this finite list. Its value at $\tau$ is nonzero.
All resulting integer polynomials have bounded coefficient
$\ell^1$-norm and degree in each variable at most some $b$.

Multiplication by one of these fixed polynomials increases the largest
coefficient in absolute value by at most its $\ell^1$-norm. Each
coefficient in the product of two variable polynomials has at most
$N_L$ summands, each bounded by $M^2$ in absolute value. Consequently
each of the four entries of $\Delta(\tau)\Gamma$ has a basis expansion
with $s$ numerator polynomials of degrees at most $2L+b$ and
coefficients bounded by $O_P(dN_L M^2)$. Conjugation changes only the
sign of the imaginary coordinate. Counting these expansions and
dividing $|X|^2$ by their number proves~\eqref{eq:gramcount}.
In a real or imaginary coordinate of $\Delta(\tau)v_h(p,q)$ only
fixed multiplication matrices act on the variable polynomials. This
gives degree at most $L+b$ and coefficients bounded by $O_P(M)$.
Counting the $2d$ real coordinates gives~\eqref{eq:hostcount},
enlarging $C$ once if necessary.

\medskip
\noindent\textit{Choosing the scale.}
Set $d=L=j$ and $M=2^j$, and denote the right side
of~\eqref{eq:hostcount} by $U_j$. With
$s_j=2sj^2(j+1)^t\log 2$ the estimates give
\[
 \log U_j=s_j+O_P(j^{t+1}),\qquad
 \log|\mathcal B|\ge2s_j-O_P(j^{t+1}).
\]
Indeed the logarithm of the class count is
$O_P((2j+b+1)^t(j+\log j))$. Also $N_{j+b}/N_j=1+O_P(1/j)$.
The increasing sequence $U_j$ satisfies
$\log U_{j+1}-\log U_j=O_P(j^{t+1})$ by the same expansion.
For a given large $n$, take the largest $j$ with $U_j\le n$.
Then $\log n=s_j+O_P(j^{t+1})$ and
$j\asymp_P(\log n)^{1/(t+2)}$. Apply Lemma~\ref{lem:lift}
using~\eqref{eq:gram}, and pad as before. The resulting logarithmic
loss relative to $2\log n$ is $O_P(j^{t+1})$, as required.
\end{proof}

\section{Common endpoints and finite counts}

The construction can place several shapes on the \emph{same} ordered
pairs of points. For instance, the two equilateral triangles on
opposite sides of a segment form a four-point set with no three
collinear. In this case a single host realizes both triangles on
$n^2\exp(-O(\sqrt{\log n}))$ different ordered segments.

\begin{corollary}\label{cor:joint}
Let $P_1,\ldots,P_l$ be fixed finite subsets of $\C$ containing $0,1$
and at least one further point each. Suppose $P=\bigcup_j P_j$ has
no $m$ collinear points. With $t$ computed for $P$, a single
$n$-point host with the same restriction admits at least the number
in~\eqref{eq:rate} of ordered pairs $(a,x)$ such that
$a+(x-a)P_j$ lies in the host for every $j$. For each fixed $j$ these
pairs give distinct unlabelled copies of $P_j$. Moreover, copies
from different selected pairs share at most one point, even when
the two shapes differ.
\end{corollary}
\begin{proof}
Use the selected pairs in the lift for $P$. Restricting to $P_j$
retains heights zero and one. Equality of two projected subsets for
that $j$ still recovers the same ordered endpoints before projection.
The images from different pairs lie in different selected copies
of the union. Their intersection is therefore of size at most one.
For the same pair, injectivity of the similarity shows that the
intersection of the two copies is exactly the image of the
intersection of the two shapes.
\end{proof}

Finally, let $I$ be the number of direct symmetries of $P$. The
similarity index used in~\cite{AF} is
$\log(I S_P(X)+n)/\log n$ for $n=|X|\ge2$.

\begin{proposition}
For every such $X$ one has $I S_P(X)\le(n-1)^2$.
Over hosts with no $m$ collinear points the index has supremum two,
which no finite host attains.
\end{proposition}
\begin{proof}
Mark $(a,x)$ for $a\ne x$ in $X$ if $a+(x-a)P\subseteq X$. Each
copy contributes exactly $I$ marks by composing a single map with
the symmetries of $P$. Fix $h\in P\setminus\{0,1\}$.
If all $n-1$ entries in row $a$ are marked, then
$f_a(x)=a+h(x-a)$ permutes $X$, since it fixes $a$ and is injective.
Two full rows $a,b$ would give a permutation $f_a\circ f_b^{-1}$
by the nonzero translation $(1-h)(a-b)$, impossible on a nonempty
finite set. Thus the total is at most $(n-1)+(n-1)(n-2)$.
It follows that $I S_P(X)+n\le n^2-n+1<n^2$.
Theorem~\ref{thm:fixed} gives the reverse limiting assertion.
\end{proof}

\paragraph{A finite illustration.}
For $P=\{0,1,\ii,1+\ii\}$ take the $24$ permutations of the list
of coordinate pairs $(0,0),(0,1),(1,0),(1,1)$ as $\mathcal B$.
Use the functional on $\C^5$ with coefficients
\[
 (463-211\ii,\ -331+1297\ii,\ 2003+521\ii,\ 127-1693\ii,\ 4013+2789\ii).
\]
This gives $24$ distinct squares on $60$ points with no three
collinear. The four slices have sizes $6,6,24,24$. One can check
the projection with integer arithmetic. Form the union of the
projected points and check its size. At each point, divide the two
components of each difference to another point by their greatest
common divisor and make the first nonzero component positive.
All $59$ normalized directions at each point are distinct.

\section*{Verification and authorship}
David LaPierre directed the research. AI agents developed the proof
through Nousphere. Gemini suggested clarifying the normalization in the lift lemma. Codex wrote
the paper and formalized both main bounds in Lean, including the
intersection guarantee. The quantitative proof constructs a
normalization, selects a finite transcendence basis and identifies
its size with the transcendence degree of the coordinate field.
The joint-pattern and symmetry consequences are written
proofs. No complete, independent human verification is claimed.

\end{document}